\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,booktabs}
\usepackage[margin=27mm]{geometry}
\usepackage{microtype}
\usepackage{xcolor}
\usepackage[colorlinks=true,linkcolor=blue!50!black,citecolor=blue!50!black,urlcolor=blue!50!black]{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}{Lemma}

\newcommand{\ii}{\mathrm i}
\newcommand{\dd}{\mathrm d}
\newcommand{\wc}{w_c}
\newcommand{\Ar}{\mathcal A}
\newcommand{\T}{\mathcal T}
\newcommand{\Deltone}{\mathcal D_1}
\title{When a Kerr--Newman Heun termination frequency is not a mode:\\
a certified angular and exterior radial obstruction}
\author{Lin Tao\\\small Independent Researcher, Shanghai, China\\\small teller.lin@outlook.com\\\small ORCID: 0009-0004-1291-515X}
\date{December 27, 2026 (Revision 1, disclosure and provenance clarification)}
\hypersetup{pdftitle={When a Kerr--Newman Heun termination frequency is not a mode},pdfauthor={Lin Tao}}
\begin{document}
\maketitle
\begin{abstract}
A frequency equation obtained from the highest-power termination condition of a confluent Heun equation is not by itself a spectral condition for a charged massive scalar on Kerr--Newman spacetime. We establish a counterexample at the subextremal parameters $M=1$, $a=4/5$, $Q=1/2$, scalar charge $q=1$, and azimuthal number $m=1$, using Heun degree $N=0$. Outward interval contractions certify an isolated unsquared termination root at the real-frequency superradiance threshold, with mass approximately $0.608366039128794$ and positive imaginary frequency approximately $0.00198255076324$. A resolvent and Schur-complement bound for the regular angular spectrum separates the lowest angular eigenvalue from the radial accessory value by more than $1.9398$ in real part. Independently, an integrated exterior radial identity excludes even nonpolynomial ingoing and decaying modes at that exact frequency. A second, parametric interval contraction and a combination of real and imaginary radial identities extend the exclusion to an explicit nonempty segment of algebraic roots strictly inside the frequency superradiance window. The result concerns these roots, not the existence of other unstable modes, a true global stability boundary, or a maximum physical growth rate. Two standalone interval checkers accompany the proof.
\end{abstract}

\section{The spectral question and the fixed benchmark}
The charged Klein--Gordon field on Kerr--Newman has two coupled separated eigenvalue problems: regularity at both angular poles and physical boundary data at the outer horizon and infinity. Exact confluent Heun transformations are valuable because they separate the algebraic termination problem from numerical integration. But a necessary equation for the frequency of a terminating solution need not enforce its accessory parameter, let alone the connection condition for an arbitrary, possibly nonpolynomial, exterior mode. This distinction is especially important if a frequency-only algebraic curve is interpreted as a physical growth curve.

The primary comparison is Baybay and Grosvenor (BG) \cite{BG}, whose separated equations (8)--(10), homotopic transformation (16)--(18), and frequency quartic (19)--(22) provide our starting convention. In their discussion in Sec.~V.A (Sec.~V.1 in the arXiv v4 HTML), independence of the resonance polynomial from the angular separation parameter is used to motivate independence of the spectral boundary from angular accuracy. Such an inference requires a simultaneous spectral compatibility result. The earlier Heun construction by Vieira, Bezerra and Muniz \cite{VBM} explicitly distinguishes the highest-power and determinant conditions in Eqs.~(67)--(70). The physical coupled equations and boundary prescriptions can also be compared with Bao, Xu and Zhang \cite{BXZ} and Furuhashi and Nambu \cite{FN}. We use neither their weak-coupling approximations nor angular eigenvalues replaced by spherical ones.

Our benchmark, denoted KN-Mod, is the degree-zero tuple selected in the internal T187 calculation and its subsequent R01/R02 mathematical audits:
\begin{equation}
 M=1,\quad a=4/5,\quad Q=1/2,\quad q=1,\quad
 m=1,\quad N=0,\quad \ell=1.\label{tuple}
\end{equation}
Here $N$ is polynomial degree, whereas $\ell$ labels an angular eigenvalue continued from the spherical spectrum. The R01/R02 provenance records identify an internal benchmark that selected a positive-growth algebraic branch at the frequency cutoff. The underlying original report is not redistributed or independently reauthenticated in this handoff; the exact tuple, defining unsquared equation and certificates below, rather than an external historical claim, specify and test the frequency. We test attainment at that specified algebraic frequency, not the optimum mass or growth value at any other frequency. We do not attribute that specific benchmark or optimum assertion to BG. In particular BG's hydrogenic correspondence $N=n+\ell$ would assign $N=1$ to $n=0,\ell=1$; their Fig.~5 comparison is not the target here. Their use of $N=0,m=1$ elsewhere does not identify our tuple with that figure. Their Eq.~(34) is a frequency cutoff, Eq.~(35) an approximate mass cutoff, and Eq.~(44) a separate algebraic boundary. Our strict segment has $\mu>\wc$, so it is not a counterexample located inside their approximate mass window.

\section{Exact separated equations and physical conditions}
Put
\begin{align}
 D&=\sqrt{M^2-a^2-Q^2},& L&=2D,\\
 r_\pm&=M\pm D,& \Delta&=(r-r_+)(r-r_-),\\
 \Ar_r&=r^2+a^2,& K(r)&=\omega\Ar_r-am-qQr,\\
 c&=a^2(\mu^2-\omega^2),&
 \wc&=\frac{am+qQr_+}{\Ar_{r_+}}.
\end{align}
In \eqref{tuple}, $D=\sqrt{11}/10>0$. We use geometrized units, BG's signature $+---$, $\rho^2=r^2+a^2\cos^2\theta$, potential $A_\nu=Qr(1,0,0,-a\sin^2\theta)/\rho^2$, and charged derivative $\nabla+\ii qA$. For the time dependence $e^{-\ii\omega t+\ii m\phi}$, positive $\Im\omega$ gives growth. In fact the charged derivative in the time-azimuth combination $\Ar_r\partial_t+a\partial_\phi$ produces $-\ii K$, and that in $a\sin\theta\partial_t+\csc\theta\partial_\phi$ produces $\ii(m\csc\theta-a\omega\sin\theta)$ with the gauge contribution cancelling. Separating the Klein--Gordon equation, the mass term splits by $\rho^2=r^2+a^2-a^2\sin^2\theta$; these combinations give the angular and radial ODEs in the common separation convention of BG:
\begin{align}
 \frac{1}{\sin\theta}(\sin\theta S')'
 +\left(\lambda+c\sin^2\theta-\frac{m^2}{\sin^2\theta}\right)S&=0,\label{ang}\\
 (\Delta R')'+\left(\frac{K^2}{\Delta}-\lambda-\mu^2\Ar_r+2am\omega\right)R&=0.\label{rad}
\end{align}
For example, the angular convention involving $\cos^2\theta$ uses $\Lambda=\lambda+c$, so $\Lambda+a^2\omega^2=\lambda+a^2\mu^2$ in the radial equation of \cite{BXZ}. In \cite{FN}, the radial separation combination includes the further shift $-2am\omega$. These are exact complex shifts, not approximations.

A physical separated growing mode here means a nonzero solution of \eqref{ang} regular at both poles, together with a nonzero solution of \eqref{rad} with the outer-ingoing and infinity-decaying conditions. Define
\begin{equation}
 \kappa=\sqrt{\mu^2-\omega^2},\quad \Re\kappa>0,\qquad
 F=M(\mu^2-2\omega^2)+qQ\omega .
\end{equation}
The physical outer-horizon exponent is $u=-\ii K(r_+)/L$, as follows directly from the indicial equation and the ingoing sign. At infinity, division by $\Delta$ gives the first derivative coefficient $2/r+O(r^{-2})$ and potential $-\kappa^2-2F/r+O(r^{-2})$. Substitution of $e^{-\kappa r}r^p$ gives $p=-1-F/\kappa$. Thus the boundary behaviours are
\begin{equation}
 R\sim C_+(r-r_+)^u,\qquad
 R\sim C_\infty e^{-\kappa r}r^{-1-F/\kappa}\quad(r\to\infty).
 \label{bc}
\end{equation}
The differentiated asymptotics follow from the nonresonant Frobenius solution at the horizon and the asymptotic stable solution at infinity. The latter exponential with wave number $k=\ii\kappa$ is also the usual upper-half-plane outgoing continuation with $\Im k>0$. We do not impose an inner-horizon condition or address lower-half-plane radiating resonances. The radial indicial equation, rather than a typographical exponent in BG Eq.~(23), fixes the horizon power in \eqref{bc}; the exponent agrees with their Eq.~(17b).

\section{The regular angular spectrum}
Let $z=\cos\theta$, $V(z)=1-z^2$. For $m=1$, define on $L^2([-1,1],\dd z)$
\begin{equation}
 H(c)=H_0-cV,\qquad
 H_0=-\partial_z[(1-z^2)\partial_z]+\frac{1}{1-z^2}.
\end{equation}
The endpoint indicial behaviours are distance to the endpoint raised to $\pm1/2$; the negative exponent is not square integrable. The regular associated-Legendre realization of $H_0$ is self-adjoint, has a complete orthogonal basis of associated Legendre functions, and has compact resolvent with simple eigenvalues $j(j+1)$, $j=1,2,\ldots$. Multiplication by $-cV$ is bounded with norm at most $|c|$, so the domain and compact-resolvent property persist. Its eigenfunctions are precisely the regular angular solutions. No self-adjointness of $H(c)$ for complex $c$ is assumed.

\begin{lemma}[Angular estimates]\label{lem:ang}
Every regular angular eigenvalue satisfies
\begin{equation}
 \lambda=\frac{\langle S,H_0 S\rangle}{\|S\|^2}-cv,
 \qquad v=\frac{\int_{-1}^1V|S|^2\dd z}{\int_{-1}^1|S|^2\dd z}\in[0,1],
 \label{expect}
\end{equation}
hence $\Re\lambda\ge 2-|c|$ and, for $\omega=w+\ii y$ with real $\mu$, $\Im\lambda=2a^2wyv$. For $|c|<0.002$ the unique eigenvalue continuing the $j=1$ level is simple and obeys
\begin{equation}
 |\lambda_{11}-(2-4c/5)|\le \frac{|c|^2}{4-2|c|}<1.01\times10^{-6}.\label{schur}
\end{equation}
\end{lemma}
\begin{proof}
The endpoint behaviour kills the angular integration-by-parts boundary term, yielding \eqref{expect} directly with the right eigenfunction. For any $\zeta$ at distance greater than $|c|$ from the unperturbed spectrum, the Neumann inverse of $H(c)-\zeta$ exists using the norm of the free resolvent. The spectrum therefore lies within distance $|c|$ of the free spectrum. On the circle of radius one around 2 the Riesz projection for $H(tc)$, $0\le t\le1$, varies continuously and retains rank one. Thus its eigenvalue lies in the disk of radius $|c|$ and has algebraic multiplicity one.

Write $P$ for projection onto the normalized $j=1$ harmonic proportional to $(1-z^2)^{1/2}$ and $P^\perp=1-P$. The diagonal expectation of $V$ is
\[
 \frac{\int_{-1}^1(1-z^2)^2\dd z}{\int_{-1}^1(1-z^2)\dd z}=\frac45.
\]
On $P^\perp$ the unperturbed distance to $\lambda_{11}$ is at least $4-|c|$. After bounded perturbation the inverse of the compressed operator minus $\lambda_{11}$ has norm at most $(4-2|c|)^{-1}$. The $P$ component of the eigenvector cannot vanish, by this invertibility. Eliminating the perpendicular component gives a scalar Schur complement with the diagonal term $2-4c/5$ and a correction bounded by the product of the two off-diagonal norms (each at most $|c|$) times the inverse norm. This proves \eqref{schur}, without truncating the angular operator.
\end{proof}

\section{Heun reduction: exponent condition and accessory condition}
In exterior coordinate $x=(r-r_-)/L>1$, equation \eqref{rad} becomes
\begin{equation}
 R_{xx}+\left(\frac1x+\frac1{x-1}\right)R_x+
 \left[\frac{K^2}{L^2x^2(x-1)^2}-
 \frac{\lambda+\mu^2\Ar_r-2am\omega}{x(x-1)}\right]R=0.
\end{equation}
Use the VBK choice
\[
 R=fU,\quad f=x^s(x-1)^u e^{tx},\qquad
 s=-\ii K(r_-)/L,\quad u=-\ii K(r_+)/L,\quad t=-L\kappa .
\]
The inner exponent is a choice of factor, not an exterior boundary datum. Substitution adds $f''/f+(1/x+1/(x-1))f'/f$ to the bracket. Indicial cancellation removes the double poles, and $t^2=L^2\kappa^2$ removes the constant. This leaves
\begin{equation}
 U''+\left(\alpha+\frac{1+\beta}{x}+\frac{1+\gamma}{x-1}\right)U'
 +\left(\frac{\xi}{x}+\frac{\zeta}{x-1}\right)U=0,
 \quad \alpha=2t,\quad\beta=2s,\quad\gamma=2u.\label{heun}
\end{equation}
In the canonical HeunC convention of \cite{VBM},
\begin{align*}
 \xi&=\tfrac12(\alpha-\beta-\gamma+\alpha\beta-\beta\gamma)-\eta,\\
 \zeta&=\tfrac12(\alpha+\beta+\gamma+\alpha\gamma+\beta\gamma)+\delta_H+\eta .
\end{align*}
At large $x$ the original potential has coefficient $-2LF$ of $1/x$; the derivative of the factor contributes $2t(s+u+1)/x$. Thus
\begin{equation}
 \xi+\zeta=2t(s+u+1)-2LF,
 \qquad \delta_H=-2LF.
\end{equation}
A degree-$N$ polynomial requires $N\alpha+\xi+\zeta=0$ by its highest power. Set
\[
 A=am+MqQ,\qquad B=2M^2-Q^2,\qquad
 G=N+1-\ii(B\omega-A)/D .
\]
Using $K_-+K_+=2(B\omega-A)$, the highest-power condition is exactly
\begin{equation}
 \frac{\delta_H}{\alpha}+\frac{\beta+\gamma}{2}+N+1=0,
 \qquad \T(\mu,\omega):=F+\kappa G=0.\label{unsquared}
\end{equation}
In particular $\alpha=-4D\kappa$, $\beta+\gamma=-2\ii(B\omega-A)/D$ and $\delta_H=-4DF$. The sign of the exponent sum matters: reversing the two displayed homotopic exponent signs would not reproduce the stated minus-sign $G$. We use the actual frequency equation and the homotopic signs in BG Eq.~(17).

Squaring yields $P=(\mu^2-\omega^2)G^2-F^2=(\kappa G-F)\T$. For clarity, in the shifted-power basis, writing $n_b=N+1$,
\begin{align*}
 D^2 P &= -D^2\mu^2(M\mu-qQ)^2+\sum_{j=1}^4 a_j(\omega^j-\mu^j),\\
 a_4&=B^2-4M^2D^2,\\
 a_3&=4MqQD^2-2AB+2\ii Bn_bD,\\
 a_2&=A^2-[(qQ)^2+n_b^2]D^2-2\ii An_bD-\mu^2 a_4,\\
 a_1&=\mu^2(2MqQD^2-a_3).
\end{align*}
This is the algebraic condition in BG Eqs.~(19)--(22), but a zero of $P$ can select the wrong square-root factor.

For polynomial compatibility, multiply \eqref{heun} by $x(x-1)$ and equate powers of $U=\sum_{j=0}^N b_jx^j$. After reversing the sign of each row and imposing the highest-power condition, the three entries in row $j$ are
\begin{align}
 T_{j,j}&=\xi-j(j+\beta+\gamma+1-\alpha),\\
 T_{j,j+1}&=(j+1)(j+1+\beta),\\
 T_{j,j-1}&=\alpha(N+1-j).
\end{align}
Indices are $0,\ldots,N$, omitting out-of-range entries. The second necessary condition is $\det T=0$ (a nonzero kernel of the finite coefficient system). For $N=0$, a nonzero constant $U$ requires $\xi=\zeta=0$ and the determinant is exactly $\Deltone=\xi$.

\paragraph{Outer residue and inner cross-check.}
Write $K_\pm=K(r_\pm)$ and $h=x-1$. At the outer singularity
$K=K_++L(2\omega r_+-qQ)h+O(h^2)$ and $x^{-2}=1-2h+O(h^2)$. The original bracket contributes
$2K_+[L(2\omega r_+-qQ)-K_+]/L^2-\lambda-\mu^2\Ar_{r_+}+2am\omega$
to the simple residue. The factor contributes $(2u+1)(t+s)+u$: indeed $f'/f=u/h+t+s+O(h)$, and $1/x+1/(x-1)=1/h+1+O(h)$. Therefore
\begin{align}
 \zeta&=\lambda_{\rm rad}-\lambda,\nonumber\\
 \lambda_{\rm rad}&=(2u+1)(t+s)+u
 +\frac{2K_+[L(2\omega r_+-qQ)-K_+]}{L^2}
 -\mu^2\Ar_{r_+}+2am\omega.\label{outer}
\end{align}
Alternatively, at $x=0$ one has $K=K_-+L(2\omega r_--qQ)x+O(x^2)$ and $(x-1)^{-2}=1+2x+O(x^2)$; the factor gives $(2s+1)(t-u)-s$. Hence
\begin{align}
 \xi &=\lambda+\xi_0,\nonumber\\
 \xi_0&=(2s+1)(t-u)-s
 +\frac{2K_-[K_-+L(2\omega r_--qQ)]}{L^2}
 +\mu^2\Ar_{r_-}-2am\omega.\label{inner}
\end{align}
At a degree-zero root of \eqref{unsquared}, $\xi+\zeta=0$ so $\lambda_{\rm rad}=-\xi_0$ and $\Deltone=\lambda-\lambda_{\rm rad}$. The two residue calculations independently determine the same required accessory value. Neither the determinant nor the highest-power condition characterizes all physical exterior modes; a nonpolynomial solution could match the ingoing and decaying lines, equivalently cause their Wronskian to vanish at an exterior matching radius. We will exclude that possibility independently.

\section{Outward certification of an exact root}\label{sec:cert}
Here and below all finite decimal endpoints in inequalities and centers are exact rationals. In \eqref{tuple}, define the real threshold $\wc$ exactly as above. Let the real mass center $\mu_0$ (not a mass threshold) and imaginary-frequency center $y_0$ be
\begin{align*}
 \mu_0&=0.608366039128793962448934614662452808605365654860442,\\
 y_0&=0.001982550763240200361122293836743491671402921914987 .
\end{align*}
The box $X=(\mu_0,y_0)+[-10^{-40},10^{-40}]^2$ is in the two real unknowns $(\mu,y)$, with $\omega=\wc+\ii y$. In the following interval proof we evaluate $H=\mu^2-\omega^2$ and
\begin{equation}
 p=\sqrt{(|H|+\Re H)/2},\qquad \kappa=p+\ii\Im H/(2p).\label{sqrt}
\end{equation}
The boxes used keep $p>0$, so the decaying square root is analytic there. Let $f=(\Re\T,\Im\T)$ and $J_X$ denote the enclosed real Jacobian with columns obtained from $\T_\mu$ and $\ii\T_\omega$. Direct differentiation gives
\begin{equation}
 \T_\mu=2M\mu+\mu G/\kappa,\qquad
 \T_\omega=-4M\omega+qQ-\omega G/\kappa-\ii B\kappa/D.
\end{equation}
Choose the rational matrix
\[
 C=\begin{pmatrix}
 0.032628168824917&0.057974764871486\\
 0.056965591191683&-0.029204696400090
 \end{pmatrix}.
\]
The outward interval operations in the independent checker (R02, 100 decimal digits) give $\det C<0$, each infinity row sum of $E=I-CJ_X$ less than $10^{-12}$, and
\begin{equation}
 -Cf(x_0)+E(X-x_0)\subset(-10^{-41},10^{-41})^2,
 \qquad x_0=(\mu_0,y_0).
 \label{contraction}
\end{equation}
Here an interval matrix times a box encloses all corresponding matrix-vector products. The mean-value integral along the line from $x_0$ to any point of $X$ proves that $x-Cf(x)$ maps $X$ strictly into itself; the row-sum bound proves contraction. Banach's theorem and invertibility of $C$ prove existence and uniqueness of an \emph{exact} real-mass unsquared root $(\mu_*,y_*)$ in $X$. Thus the definition of the selected root uses no rounded equality.

For independent verification, the R01 checker works instead with $P$, using
\begin{align*}
 P_\mu&=2\mu G^2-4M\mu F,\\
 P_\omega&=-2\omega G^2-2\ii HGB/D-2F(-4M\omega+qQ),\\
 C_P&=\begin{pmatrix}0.226916614045977&0.466239517620894\\
 0.456796355500486&-0.200749309671353\end{pmatrix}.
\end{align*}
At 80 decimal digits it verifies the same row-sum and inclusion bounds as \eqref{contraction} for the squared system, including $\det C_P<0$. In $X$ the opposite factor does not vanish, $|F-\kappa G|^2>0.001$. Thus both certificates select the same root and it is not an extraneous squared root. Both check simplicity at the fixed exact mass, using $|P_\omega|^2>1$ and, in R02, $|\T_\omega|^2>1$ (with $P_\omega=(\kappa G-F)\T_\omega$ at the root).

The strict outward enclosures include
\begin{align*}
 0.60739074305574586&<\wc<0.60739074305574587,\\
 0.00198&<y_*<0.00199,\\
 0.04402&<\Re\kappa<0.04403,\qquad
 -0.02736<\Im\kappa<-0.02735.
\end{align*}
The root mass is above $\wc$. These values identify the internal KN-Mod boundary frequency by its defining equation and reported digits, without claiming a global tracing or uniqueness of algebraic roots at other masses.

\begin{table}[htbp]
 \centering
 \caption{Strict rectangular enclosures at the certified root and throughout the parametric frequency box of Sec.~\ref{sec:segment} (R02). The angular eigenvalue is the actual regular eigenvalue, not a truncation.}
 \label{tab:vals}
 \begin{tabular}{@{}lll@{}}
 \toprule
 Quantity & Real part & Imaginary part\\
 \midrule
 $\lambda_{11}$ & $(1.99938,1.99940)$ & $(0.00123,0.00124)$\\
 $\lambda_{\rm rad}$ & $(0.05954,0.05955)$ & $(0.76279,0.76280)$\\
 $\Deltone$ at a termination root & $(1.9398,1.9400)$ & $(-0.7616,-0.7615)$\\
 \bottomrule
 \end{tabular}
\end{table}
The checkers evaluate $c$ with $|c|<0.002$ and enclose $2-4c/5$ in each coordinate enlarged by $1.01\times10^{-6}$, as justified in Lemma~\ref{lem:ang}. They use the independent inner and outer residues \eqref{inner} and \eqref{outer}, respectively. Table~\ref{tab:vals} gives relaxed strict rectangles. In particular $\Re\Deltone>1.9398$ for $\ell=1$; for any regular angular level at fixed $m=1$, $\Re\lambda\ge2-|c|>1.998$ whereas $\Re\lambda_{\rm rad}<0.06$. No regular angular eigenvalue can satisfy the degree-zero accessory condition at the root.

\section{Exterior integral exclusion at the exact threshold}
\begin{lemma}[Physical integral identities]\label{lem:identities}
For a physical growing separated mode as in \eqref{bc}, with nonresonant horizon exponents and $\Re\kappa>0$, write $\omega=w+\ii y$, $y>0$, and $K_R=w\Ar_r-am-qQr$. Then
\begin{align}
 0&=\int_{r_+}^\infty\left[\frac{\Ar_rK_R}{\Delta}+am-a^2wv\right]|R|^2\dd r,\label{imag}\\
 \int_{r_+}^\infty\left[\Delta|R'|^2+y^2\frac{\Ar_r^2}{\Delta}|R|^2\right]\dd r
 &=\int_{r_+}^\infty\left[\frac{K_R^2}{\Delta}-\Re\lambda-\mu^2\Ar_r+2amw\right]|R|^2\dd r.\label{real}
\end{align}
\end{lemma}
\begin{proof}
At the horizon $\Re u=y\Ar_{r_+}/L>0$. For a nonresonant ingoing Frobenius solution the boundary term $\Delta\bar R R'$ is $O((r-r_+)^{2\Re u})$; the integrands involving $\Delta|R'|^2$ and $|K|^2|R|^2/\Delta$ are $O((r-r_+)^{2\Re u-1})$. All terms are integrable, including $\Ar_r^2|R|^2/\Delta$. The stable infinity behaviour is exponentially decaying with its derivative, hence also integrable and has zero boundary term. Integrate \eqref{rad} against $\bar R$, first with finite endpoint cutoffs and then take the limits using these estimates. Insert $K=K_R+\ii y\Ar_r$ and the exact angular identity $\Im\lambda=2a^2wyv$ from \eqref{expect}. The imaginary part divided by $2y$ gives \eqref{imag}; the real part rearranges to \eqref{real}.
\end{proof}

At the certified root $w=\wc$, the real horizon power lies in $(0.00721,0.00722)$, so twice the exponent cannot be an integer. Lemma~\ref{lem:identities} applies to any hypothetical physical solution with any regular fixed-$m$ angular eigenvalue. At this frequency,
\[
 K_R=(r-r_+)\big[\wc(r+r_+)-qQ\big],
 \qquad \frac{\Ar_r K_R}{\Delta}=
 \frac{\Ar_r[\wc(r+r_+)-qQ]}{r-r_-}>0
 \quad(r>r_+).
\]
The rational bounds $D\in(0.33,0.34)$, $\wc\in(3/5,5/8)$ (by the threshold enclosure, or direct substitution) imply
\[
 2\wc r_+-qQ>2(3/5)(133/100)-1/2>1,\qquad
 am-a^2\wc>4/5-(16/25)(5/8)=2/5 .
\]
Therefore the bracket in \eqref{imag} exceeds $2/5$ for every exterior point and $v\in[0,1]$. The integral is strictly positive for a nonzero $R$, a contradiction. No polynomial assumption or condition at $r_-$ is involved. The exact algebraic root is not a physical upper-half-plane quasibound or outgoing quasinormal frequency in the stated sector.

\section{An explicit strict-frequency superradiant segment}\label{sec:segment}
Pointwise positivity at $w=\wc$ does not alone extend to $w<\wc$: a negative horizon singularity reappears. We first certify a parametric algebraic branch, then use the two integral identities to show it is nonphysical.

\subsection{Parametric contraction}
Use the same rational centers $\mu_0,y_0$ and $\omega_0=\wc+\ii y_0$. On the mass interval $|\mu-\mu_0|\le 10^{-10}$, take the complex square
\[
 \mathcal B=\{\omega:\ |\Re(\omega-\omega_0)|,\ |\Im(\omega-\omega_0)|\le2\times10^{-10}\}.
\]
The rational complex preconditioner is
\[
 C_\omega=-0.031373311971080+0.055745095427302\ii .
\]
For a complex scalar $z$, the induced real infinity matrix norm of multiplication by $z$ is $|\Re z|+|\Im z|$. The R02 checker verifies on the full product box
\[
 \|1-C_\omega\T_\omega\|_\infty<10^{-6},\qquad |C_\omega|>0.
\]
The center displacement is bounded by the value at $(\mu_0,\omega_0)$ plus the real mass mean-value bound for $-C_\omega\T_\mu(\mu,\omega_0)$. More explicitly, in each component $j\in\{\Re,\Im\}$ the sum
\begin{align*}
 |j(-C_\omega\T(\mu_0,\omega_0))|
 &+10^{-10}\sup_{|\mu-\mu_0|\le10^{-10}}|j(-C_\omega\T_\mu(\mu,\omega_0))|\\
 &+2\times10^{-10}\sup_{|\mu-\mu_0|\le10^{-10},\,\omega\in\mathcal B}\|1-C_\omega\T_\omega\|_\infty
 <1.1\times10^{-10}
\end{align*}
(where the last supremum ranges over the specified mass interval) is verified by outward arithmetic. This is less than the square radius. The map $\omega\mapsto\omega-C_\omega\T(\mu,\omega)$ is thus a contraction into the interior uniformly for every such real mass. At each mass there is a unique unsquared zero in the square. Since the same box has $|\T_\omega|^2>1$, the implicit-function theorem gives an analytic branch locally, and uniqueness joins those local branches on the entire interval. The boundary root already certified in Sec.~\ref{sec:cert} lies on this branch.

The checker further verifies throughout the product box
\begin{equation}
 0.9<\Re(-\T_\mu/\T_\omega)<1.1,\qquad
 y>0.0019,\quad\Re\kappa>0.04,\quad\mu>\wc,
 \label{boxbounds}
\end{equation}
and all angular and accessory bounds of Table~\ref{tab:vals}, including $0.00721<\Re u<0.00722$. Along the branch $\dd\omega/\dd\mu=-\T_\mu/\T_\omega$. The real part of this derivative is positive; for every mass in the explicit nonempty half-open interval
\begin{equation}
 \boxed{\mu_0-10^{-10}\le\mu<\mu_*} \label{segment}
\end{equation}
the deficit $\delta=\wc-\Re\omega$ satisfies $0<\delta<10^{-9}$, by the slope bound and the $10^{-40}$ boundary box. Consequently these growing algebraic roots satisfy $0<\Re\omega<\wc$ and $\mu>qQ/M=1/2$, and remain on the decaying square-root branch. The endpoint at $\mu_*$ itself is equality, not strict superradiance.

\subsection{Real and imaginary identities combined}
Suppose a physical solution exists at any of the frequencies on \eqref{segment}. The horizon exponents are nonresonant (the real part of twice $u$ lies strictly between 0 and 1) and the infinity decay is uniform by \eqref{boxbounds}, so Lemma~\ref{lem:identities} applies. Put
\[
 K_c=\wc\Ar_r-am-qQr=(r-r_+)(\wc r+b),\quad b=\wc r_+-qQ>0,
 \qquad K_R=K_c-\delta\Ar_r .
\]
Since $K_c\ge0$ in the exterior, $K_R^2\le K_c^2+\delta^2\Ar_r^2$, and
\[
 K_c^2/\Delta=\frac{r-r_+}{r-r_-}(\wc r+b)^2\le(\wc r+b)^2 .
\]
The real identity \eqref{real} then implies
\begin{multline}
 \int_{r_+}^\infty\left[\Delta|R'|^2+(y^2-\delta^2)
 \frac{\Ar_r^2}{\Delta}|R|^2\right]\dd r\\
 \le\int_{r_+}^\infty[ K_c^2/\Delta-\Re\lambda-\mu^2\Ar_r+2amw]|R|^2\dd r .
 \label{realineq}
\end{multline}
By Lemma~\ref{lem:ang}, $\Re\lambda>0$. Together with $w\le\wc$, the checker verifies the rational bounds
\[
 0<b<0.32,\quad \wc b<0.2,\quad
 \mu^2-\wc^2>0.0006,\quad 2am\wc<1 .
\]
Dropping the negative mass term $-\mu^2 a^2$ gives a uniform upper bound on the right integrand coefficient of \eqref{realineq}, via completing the square:
\begin{align*}
 -(\mu^2-\wc^2)r^2+2\wc b r+b^2+2am\wc
 &\le\frac{(\wc b)^2}{\mu^2-\wc^2}+b^2+2am\wc\\
 &<\frac{0.2^2}{0.0006}+0.32^2+1<100 .
\end{align*}
Define $I_0=\int_{r_+}^\infty |R|^2\dd r>0$ and
$I_2=\int_{r_+}^\infty \Ar_r^2|R|^2/\Delta\,\dd r>0$. Both are finite by the boundary estimates. Discarding the nonnegative gradient integral gives
\begin{equation}
 (y^2-\delta^2) I_2<100 I_0.\label{boundreal}
\end{equation}
The imaginary identity \eqref{imag} instead gives
\[
 \delta I_2=\int_{r_+}^\infty[\Ar_r K_c/\Delta+am-a^2wv]|R|^2\dd r
 > (2/5) I_0.
\]
The last inequality follows from $w>0$, $w\le\wc$, $0\le v\le1$, and the same exact threshold positivity proved above. Multiplying \eqref{boundreal} by $\delta>0$ and using $y^2-\delta^2>0$ now requires
\begin{equation}
 100\delta>\frac25 (y^2-\delta^2).\label{necessary}
\end{equation}
But the left side is less than $10^{-7}$, whereas the right exceeds the exact rational number
\[
 \frac25[(0.0019)^2-(10^{-9})^2]
 = 0.0000014439999999996 > 10^{-7}.
\]
The contradiction excludes even nonpolynomial physical modes on the whole strict segment, for every regular angular level with $m=1$. No radial shooting or continuity estimate of a matching Wronskian is needed.

\section{Main theorem and scope}
\begin{theorem}[Certified frequency-only nonmode branch]
For the fixed parameters \eqref{tuple}, there is a unique solution of the degree-zero unsquared termination equation \eqref{unsquared} with $\omega=\wc+\ii y$ in the real box $X$ of Sec.~\ref{sec:cert}. It has positive imaginary frequency, a decaying square root, and is simple at the exact root mass. At the root, and along the explicit strict-frequency segment \eqref{segment}, the degree-zero determinant cannot vanish with any regular angular eigenvalue at $m=1$. Moreover, none of these frequencies is a physical growing exterior mode in the stated sector, even if nonpolynomial solutions are permitted.
\end{theorem}
\begin{proof}
The two real interval contractions and nonzero opposite factor prove the boundary assertion; the parametric contraction proves the branch and the strict segment. Lemma~\ref{lem:ang}, the residue formulas, and Table~\ref{tab:vals} prove all fixed-$m$ accessory exclusions. Lemma~\ref{lem:identities} with the threshold factorization proves the boundary nonmode statement; \eqref{necessary} contradicts the rational bounds on the strict segment.
\end{proof}

The first missing implication from a frequency-only termination root is simultaneous angular-accessory compatibility. Even full polynomial termination is a specialized ansatz, not a characterization of the exterior spectrum. The independent radial integral proof is what excludes accidental equality with a nonpolynomial mode in this example. Consequently neither certifying the algebraic equation more accurately nor supplementing it by the strict frequency inequality is sufficient to obtain a physical eigenpair.

The interval width is a conservative exclusion certificate, not a maximal interval. No conclusion is made that the black hole is stable at the selected mass, that other growing modes are absent, that every Heun root is spurious, that a true global instability boundary is known or shifted by a specified amount, or that any global physical growth maximum or upper bound has been obtained. The reported positive algebraic growth is not attained at the selected frequency; coincidence of a numerical optimum mass or growth value elsewhere is not excluded. The primary literature's other plots, weak-coupling approximations and hydrogenic comparisons are outside the scope of this theorem.

\section*{Reproducibility and provenance}
Two independent Python 3 checkers accompany the article. R01 uses a squared-polynomial contraction with branch rejection and the inner residue; R02 uses the unsquared equation directly, the outer residue, and a uniform parametric contraction with rational integral bounds. Both run without private archives in standalone mathematical mode. Their interval arithmetic uses \texttt{mpmath.iv} (80 and 100 decimal digits); exact rational constants are enclosed outward and all assertions are strict. The analytic operator and ODE arguments are supplied in the article; the backend is trusted, not formally verified. The checkers are not mode finders and do not claim authentication when the optional archive argument is absent. The accompanying README records the exact input and checker hashes and compilation steps. No private input archive is necessary to reproduce the mathematics.

\section*{AI disclosure}
This work was developed under the author's direction with extensive assistance from generative AI in mathematical research and manuscript preparation. The AI assistant contributed to the mathematical arguments and drafted most of the manuscript.

\bibliographystyle{unsrt}
\bibliography{T187_A_Rev1}
\end{document}